\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{hyperref}
\hypersetup{colorlinks=true,allcolors=blue,pdftitle={Exact Spin-Sign Ambiguity of Two Kerr Polarization Subrings},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\e}{\boldsymbol{e}}
\newcommand{\kvec}{\boldsymbol{k}}
\newcommand{\Bvec}{\boldsymbol{B}}
\title{Exact Spin-Sign Ambiguity of Two Kerr Polarization Subrings}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\texttt{teller.lin@outlook.com}\\ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Can the normalized complex polarization modes of the direct and first
indirect images identify the sign of Kerr spin? We prove an exact
nonidentifiability result for a stationary equatorial thin ring at radius
six in unit-mass Kerr with spins $a=\pm 1/2$, viewed on the axis. The
emitter is at rest in the local zero-angular-momentum frame, and a single
unrestricted magnetic direction is shared by both image branches.
With fixed positive linear-polarization fraction and no Faraday effects,
an open dense set of ordered normalized $\beta_2$ pairs is attainable
for both spin signs. We certify the actual null-ray branches and construct
the common field by a two-dimensional linear inverse after exact
polarization transport. The resulting worst-case signed-spin absolute
error and randomized sign-classification error are both $1/2$ even
without measurement noise. The conclusion concerns only the two
normalized modes, not full images or constrained plasma models.
\end{abstract}

\section{Observation model and result}
Polarization in lensed Kerr images encodes both spacetime geometry and
source magnetic structure. Exact geodesic and polarization calculations
for equatorial emitters \cite{gelles}, approximate correlations between
subimage modes \cite{palumbo}, and studies of joint spin and emission
geometry \cite{bernshteyn} motivate a precise finite-observation
question. We ask whether a pair of exact complex modes determines spin
sign even when the two image branches must use the same source field.

Fix units with black-hole mass $M=1$, the two signed spins
$a\in\{-1/2,1/2\}$ relative to a fixed oriented axis, and a stationary,
axisymmetric, infinitesimally thin equatorial emitting ring at
Boyer--Lindquist radius $r_s=6$. The observer is at infinity on the
north axis. Each emitter is at rest in its local zero-angular-momentum
observer (ZAMO) frame. A single unit real magnetic vector $\Bvec$ has
constant components in the axisymmetrically rotated ZAMO triads; its
direction is otherwise arbitrary. The same $\Bvec$ must be used for both
branches in one spin world, but it is a nuisance parameter and may differ
between worlds. There is no Faraday rotation, and optically thin
emission has a stipulated fixed fractional linear polarization
$0<p\le1$, common to both branches and worlds. For the unit local ray
direction $\kvec$, the emitted electric line is along
$\kvec\times\Bvec$. We require nonzero pitch angle and positive finite
flux on each selected branch; the flux need not be known or equal
between worlds. A thin image ring is understood as a finite flux measure.

On a fixed oriented Cartesian screen let $\varphi$ be the azimuth
and let $\chi$ be the electric angle modulo $\pi$, with
$\dd Q+i\dd U=p e^{2i\chi}\dd I$. For the isolated direct ($i=0$)
and first indirect ($i=1$) images define
\begin{equation}
 \beta_{2,i}=\frac{\int e^{-2i\varphi}(\dd Q_i+i\dd U_i)}
 {\int\dd I_i}.\label{eq:beta}
\end{equation}
Only this ordered pair is measured; neither image radius nor flux
is included in the record.

\begin{theorem}\label{th:main}
For the model above, there are sets $F_0,F_1\subset S^1$ of at most two
points each such that every $(z_0,z_1)\in
(S^1\setminus F_0)\times(S^1\setminus F_1)$ is realized as
$(\beta_{2,0},\beta_{2,1})=(pz_0,pz_1)$ by each spin sign, using one
legal magnetic direction per world with nonzero pitch on both rays.
Consequently the exact minimax absolute error for estimating $a$ is
$1/2$, including for randomized estimators under expected absolute
loss. A deterministic sign classifier must fail somewhere; the
minimax randomized sign-classification error is $1/2$.
\end{theorem}

The proof first establishes the actual distinct rays, rather than
assuming two abstract independent polarization planes. It then uses
the common magnetic-vector constraint explicitly.

\section{Exact ray branches}
\subsection{Separated equations and exterior turning geometry}
Let $A=a^2=1/4$, $\Delta=r^2-2r+A$, and
$\Sigma=r^2+A\cos^2\theta$. We rescale the future photon energy
to one. Its conserved axial angular momentum vanishes ($\lambda=0$)
for finite impact at the axis, where the axial Killing vector
vanishes. The exact separated null equations in the Mino parameter
$\gamma$ (affine parameter divided differentially by $\Sigma$)
are \cite[Eqs.~(9)--(15), (37)]{gelles}
\begin{equation}
 \left(\frac{\dd r}{\dd\gamma}\right)^2
 =R_b(r)=(r^2+A)^2-\Delta b^2,\qquad
 \left(\frac{\dd\theta}{\dd\gamma}\right)^2
 =\Theta_b(\theta)=b^2-A\sin^2\theta .\label{eq:pot}
\end{equation}
Here $b^2=\eta+A$ is the squared screen impact radius and $\eta$ is
the energy-scaled Carter constant. At equatorial emission $\eta\ge0$;
$\eta=0$ gives an equatorial angular equilibrium and cannot reach the
pole in finite Mino time. Thus $b>\sqrt A$ and the one-quadrant angular
time is
\begin{equation}
 G(b)=\int_0^{\pi/2}\frac{\dd\theta}{\sqrt{b^2-A\sin^2\theta}},
 \qquad \frac{\pi}{2b}\le G(b)\le
 \frac{\pi}{2\sqrt{b^2-A}}.\label{eq:G}
\end{equation}
It is finite and strictly decreasing. Backward tracing from the
north axis takes time $G$ to the first equatorial crossing and $3G$
to the second, passing the south axis in between. An axis crossing
is regular in a nonsingular frame; the spherical coordinate reflects
and the azimuth shifts by $\pi$. This is the half-orbit enumeration
$i=0,1$ for the equatorial source. Since the stationary ring exists
at every azimuth, the remaining separated equations determine the
emission azimuth and time and impose no additional source constraint.

On $r>r_+=1+\sqrt3/2$ write $h(r)=(r^2+A)/\sqrt\Delta$.
Differentiation gives
\[
 (h^2)'=\frac{2(r^2+A)}{\Delta^2}N(r),\qquad
 N(r)=r^3-3r^2+Ar+A.
\]
At $r_+$, $N<0$ by the identity
$N=2r\Delta-(r-1)(r^2+A)$; $N(2)=-13/4$ and $N(3)=1$.
Since $N''=6(r-1)>0$, convexity makes $N<0$ on $[r_+,2]$;
$N'(2)=1/4>0$ gives strict increase on $[2,\infty)$.
Hence $h$ has a unique, nondegenerate minimum at
$r_{\rm ph}\in(2,3)$. Define $b_c=h(r_{\rm ph})$ and
$b_{\max}=h(6)$. We have $b_c>\sqrt A$, since
$h^2-A=(r^4+Ar^2+2Ar)/\Delta>0$.
For $b_c<b\le b_{\max}$ the outer radial root $t\in(r_{\rm ph},6]$
is unique on the increasing branch, with $b=h(t)$.

The radial times for the outgoing and inward-then-outgoing
launches, respectively, are
\begin{equation}
 I(b)=\int_6^\infty\frac{\dd r}{\sqrt{R_b(r)}},\quad
 J(b)=I(b)+2\int_t^6\frac{\dd r}{\sqrt{R_b(r)}}.\label{eq:IJ}
\end{equation}
The first is defined for $\sqrt A<b\le b_{\max}$ and the second for
$b_c<b\le b_{\max}$. At $b_{\max}$ the launch is tangent and
$J=I$. These possibilities exhaust the escaping rays: $b>b_{\max}$
cannot reach the ring, $b<b_c$ has no exterior root for an inward ray,
and the double root at $b=b_c$ takes infinite Mino time to reach.
For $b>b_c$ only the outer allowed region connects to infinity;
the inward branch reverses once at its simple outer root.
Thus the first two equatorial-crossing images solve $I=G$ or $J=G$,
and $I=3G$ or $J=3G$, respectively.

\subsection{Branch uniqueness and strict separation}
\begin{lemma}\label{lem:rays}
There is exactly one direct image, launched outward, and exactly one
first indirect image, launched inward and turning outward. Their
impact radii satisfy
\[
 b_c<b_1<\sqrt{1681/46}<b_0<b_{\max}.
\]
\end{lemma}
\begin{proof}
At an outer turning radius $t$, make the substitutions $x=t/r$
and $x=\sin v$. Set
\[
 B_t=\frac{2b^2}{t^3},\quad U_t=\frac{A(b^2-A)}{t^4},
 \quad H_t(x)=1-\frac{B_t x^2}{1+x}+U_t x^2 .
\]
(The scalar $B_t$ does not denote the magnetic vector.)
Using $R_b(t)=0$ gives the algebraic identity
\begin{equation}
 \frac{x^4 R_b(t/x)}{t^4}=(1-x^2)H_t(x).\label{eq:factor}
\end{equation}
The outer root is simple; thus $H_t>0$ on $[0,1]$.
With $\omega=\arcsin(t/6)$ the two radial times are
\begin{align}
 tI&=\int_0^\omega H_t(\sin v)^{-1/2}\,\dd v,\notag\\
 tJ&=\left(\int_0^{\pi/2}+\int_\omega^{\pi/2}\right)
 H_t(\sin v)^{-1/2}\,\dd v.\label{eq:trans}
\end{align}
Let $D_t=1-B_t/2$. Since $x^2/(1+x)\le1/2$,
$H_t\ge D_t$. We use this bound at two specific radii where
$D_t>0$.

At $t_*=9/2$, direct evaluation yields
$b_*^2=1681/46<37$ and $D_*=10043/16767>7/12$.
The bounds $3/4<\arcsin(3/4)<7/8$ follow from
$\sin v<v$ and $\sin(7/8)\ge7/8-(7/8)^3/6>3/4$.
Use the elementary rational bounds $157/50<\pi<22/7$.
The strict square comparisons for the two integrals are certified by
\begin{align*}
 (157/50)^2t_*^2(7/12)-4\cdot37(7/8)^2
 &=126161/40000>0,\\
 9(157/50)^2t_*^2(7/12)-4\cdot37(22/7-3/4)^2
 &=393539501/1960000>0.
\end{align*}
Together with \eqref{eq:G} and \eqref{eq:trans} these imply
$I(b_*)<G(b_*)$ and $J(b_*)<3G(b_*)$.
At $t=6$ the values satisfy $b_{\max}^2=21025/388<55$,
$b_{\max}^2-A>36$, $B_t>2U_t$, and $D_t>7/10$.
Then $H_t\le1$, so $I(b_{\max})\ge\pi/12>G(b_{\max})$.
Also
\[
 \frac{I(b_{\max})}{G(b_{\max})}\le
 \frac{b_{\max}}{6\sqrt{D_t}}<3
\]
because $55<9\cdot36\cdot(7/10)$.
The ratio $I/G$ increases strictly: its numerator increases
and its denominator decreases. Continuity through the tangent
endpoint follows by monotone convergence to the integrable
simple-root singularity. Hence $I/G=1$ has a unique root in
$(b_*,b_{\max})$ and $I/G=3$ has none.

For the inward ratio, parameterize by $t$ and use $w=1/t<1/2$.
Define
\[
 d=1-2w+Aw^2,\qquad f=\frac{(1+Aw^2)^2}{d}=\frac{b^2}{t^2}.
\]
Here $d>0$, $d'<0$ (derivative in $w$), and $f$ strictly
increases in $w$. The identities
\[
 B_t=2wf,\quad B_t-2U_t=2w(1-Aw)f+2A^2w^4,quad
 \frac{b^2-A}{t^2}=\frac{1+Aw^2+2Aw^3}{d}
\]
show that all three quantities strictly decrease with $t$:
in particular $w(1-Aw)$ increases for $0<w<1/2$.
Writing
\[
 H_t(x)=1-x^2\left\{
 B_t\left(\frac1{1+x}-\frac12\right)+\frac{B_t-2U_t}{2}\right\}
\]
shows $H_t$ strictly increases with $t$ for $x>0$.
Both integrals in the expression for $tJ$ therefore decrease
strictly, with the second losing its lower interval as $t$ increases.
Additionally
\[
 tG(h(t))=\int_0^{\pi/2}
 \left(\frac{b^2-A}{t^2}+\frac{A}{t^2}\cos^2 v\right)^{-1/2}\dd v
\]
strictly increases. It follows that $J/G$ decreases strictly
on $(r_{\rm ph},6]$ under $b=h(t)$. The derivatives are strict
in the interior by the same smooth factor comparisons.
As $t\downarrow r_{\rm ph}$ the limiting radial polynomial
has a double zero at $r_{\rm ph}$ with positive quadratic
coefficient. Fatou's lemma, applied to the turning integrand
extended by zero below $t$, gives $J\to\infty$ while $G$
remains finite. Our two comparison points imply a unique
root of $J/G=3$ in $(b_c,b_*)$ and none of $J/G=1$.
This gives both assertions and excludes tangent emission.
\end{proof}

\section{Exact transport and the common magnetic field}
\subsection{Local directions and polarization map}
At the emitting equator let
$\Xi=(r^2+A)^2-A\Delta\sin^2\theta$ and let
$\alpha_Z=\sqrt{\Delta\Sigma/\Xi}$ denote the ZAMO lapse, with
angular velocity $\omega_Z=2ar/\Xi$. From the actual covariant
photon momentum $p_t=-1$, $p_\phi=0$,
$p_\theta=\pm\sqrt\eta$ at the equator, the local photon energy
is $E_Z=1/\alpha_Z$. In the right-handed spatial triad of increasing
$r,\theta,\phi$, the unit direction of each ray satisfies
\begin{equation}
 k_i^{(\phi)}=0,\qquad
 |k_i^{(\theta)}|=\frac{\alpha_Z}{6}\sqrt{b_i^2-A}.\label{eq:k}
\end{equation}
By Lemma~\ref{lem:rays}, the second magnitudes differ strictly:
the two meridional directions are neither parallel nor antiparallel.
Their emission locations for a reference screen angle may have
different azimuths and times. The axial isometry identifies their
triads, and stationarity and axisymmetry make the same field components
the correct shared constraint.

The roots are nontangent and simple by the strict derivatives above.
At fixed $b$, differentiation of $I/G$ and $J/G$ with respect to
the source radius gives, respectively,
$-1/(G\sqrt{R_b(r_s)})$ and $+1/(G\sqrt{R_b(r_s)})$.
Both are finite nonzero. Thus the local radial image map has finite
nonzero magnification by the implicit function theorem. The azimuthal
map is an axial rotation; the finite redshift and nonzero polar
momentum are also consistent with the assumed positive finite
ring flux whenever pitch is nonzero.

For photon momentum $P$, the physical polarization plane is
$P^\perp/\mathbb RP$ with its Euclidean quotient metric.
The emitter-rest gauge identifies this space with $\kvec_i^\perp$:
one adds a multiple of $P$ to make the representative orthogonal
to the future emitter velocity, which has nonzero inner product
with $P$. Parallel transport preserves $P$ and the Lorentz metric,
hence induces a real linear isometric bijection on the quotient.
The escaping asymptotic limit exists and is invertible: in
asymptotically Cartesian orthonormal frames the connection on the
tail is $O(r^{-2})$, integrable along the escaping ray whose affine
radial speed tends to one. Passage through an axis is described in
regular frames. Equivalently, one can use the exact Penrose--Walker
transport in \cite{gelles}. At a fixed reference screen azimuth
we denote the resulting isometry by
$T_{a,i}:\kvec_i^\perp\longrightarrow\mathbb R^2$.

By axial covariance, a screen rotation by $\varphi$ rotates the
emission direction and transported electric line together.
Consequently $\chi_i(\varphi)=\chi_i(0)+\varphi\pmod\pi$,
and \eqref{eq:beta} becomes
\begin{equation}
 \beta_{2,i}=p e^{2i\chi_i(0)}.\label{eq:phase}
\end{equation}
The flux weight cancels for each isolated image separately.
No relationship between transport angles for the two spin signs,
and no approximate subring-conjugation formula, is assumed.

\subsection{A simultaneous two-dimensional inverse}
Fix one spin world and any two desired phases $z_i\in S^1$.
Choose unit screen vectors $s_i$ with
$(s_{i,x}+i s_{i,y})^2=z_i$ and pull them back by $T_{a,i}^{-1}$
to unoriented electric lines $E_i\subset\kvec_i^\perp$.
Let $\e_\phi$ be the shared azimuthal unit vector and set
$\boldsymbol h_i=\kvec_i\times\e_\phi$.
By \eqref{eq:k}, the vectors $\boldsymbol h_i$ lie in the common
meridional plane and form independent unit directions. The basis
$(\boldsymbol h_i,\e_\phi)$ spans $\kvec_i^\perp$.
Exclude only the line $E_i=\mathbb R\e_\phi$.
Each remaining target line has a unique representative
$\boldsymbol h_i+\rho_i\e_\phi$ for some real $\rho_i$.

Set $\Bvec_{\rm un}=\e_\phi+\boldsymbol v$, with
$\boldsymbol v$ in the common meridional plane. Vector algebra gives
\[
 \kvec_i\times\Bvec_{\rm un}
 =\boldsymbol h_i-(\boldsymbol h_i\cdot\boldsymbol v)\e_\phi .
\]
Thus the desired two polarization lines are simultaneously obtained
by solving
\begin{equation}
 \boldsymbol h_i\cdot\boldsymbol v=-\rho_i,\qquad i=0,1.
 \label{eq:inverse}
\end{equation}
This is an invertible real two-by-two system. Normalize
$\Bvec=\Bvec_{\rm un}/|\Bvec_{\rm un}|$; both cross products have
nonzero norm because their $\boldsymbol h_i$ components are nonzero.
This construction uses one, not two, magnetic vectors, and supplies
the exact target phases by \eqref{eq:phase}.

\begin{proof}[Proof of Theorem~\ref{th:main}]
For fixed $(a,i)$ the excluded projective line maps under the
isometry $T_{a,i}$ to precisely one screen phase. The sufficient
set for that spin world is therefore the product of two punctured
circles. Intersect the two spin worlds' sufficient sets to exclude
at most two points in each coordinate. The result is an open dense
nonempty subset of $S^1\times S^1$, realized by
\eqref{eq:inverse} independently for the two spin signs.
In fact each coordinate can be chosen among the three cube roots of
unity, so at least one of those nine pairs is common.

At any such common record a deterministic sign choice is wrong in
one world. For every real estimate $x$,
$|x-1/2|+|x+1/2|\ge1$. The same inequality holds in expectation
under any randomized estimator, whose output law at the common
record is identical in the two worlds. Therefore the worst expected
absolute loss is at least $1/2$, attained by the constant zero
estimator. Likewise the sign-classification error probabilities
in the two worlds sum to one; the worst is at least $1/2$,
attained by a fair coin. These bounds concern exactly the stated
two-spin parameter set and observations.
\end{proof}

\section{Scope and relation to prior work}
The local equatorial-emitter construction and exact Kerr polarization
transport in Ref.~\cite{gelles} accommodate more general inclinations,
boosts and field directions. Their spin-reflection symmetries
(Appendix C) are not the same as equality at a fixed oriented screen;
the equality above is obtained by solving the shared-field inverse.
Reference~\cite{palumbo} describes near-conjugation and departures
in adjacent polarized subimages, with GRMHD comparisons; no such
approximation is used here. Reference~\cite{bernshteyn} examines the
normalized direct and indirect modes in conical emission models,
including magnetic-geometry-dependent phase trends and the role of
magnetic priors in spin inference. Its numerical face-on case is
near the axis rather than at the exact pole. Our result is an exact
common-record theorem within a narrower prior, not a contradiction of
those trends nor a first observation of magnetic uncertainty.

The nonidentifiability follows from actual distinct Kerr ray
directions and a shared source nuisance, despite perfect calibration
and noiseless records. Extra measurements (including radii,
intensities and additional branches), off-axis viewing, extended
emission, or restrictions linking the field to the plasma or spin
can change the inverse problem. No assertion about those cases or
about full images, magnetohydrodynamic dynamics or instrument
performance follows from this proof.

\paragraph{Reproducibility.}
The accompanying source archive includes exact rational and symbolic
checks of the separator margins, radial factorization, monotonic
factors and simultaneous field inverse. They do not replace
the continuum arguments above.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI (ChatGPT) in mathematical research and manuscript preparation.

\end{document}